\documentclass[11pt,a4paper]{article}

\newcommand{\PaperTitle}{A sharp growth criterion for boundedness in a conservative reaction-diffusion system}
\newcommand{\RunningTitle}{Boundedness in a conservative reaction-diffusion system}
\newcommand{\PaperSubject}{Parabolic equations and systems}
\newcommand{\PaperDate}{%
  Version 2, 18 December 2026%
  \qquad \href{https://hexagonmath.org/2612.03890v1}{First version}}
\newcommand{\RevisionNote}{The revision adds a formal proof of the local estimate for recent sources.}
\newcommand{\AuthorName}{Niklas Friedrich Gerstner}
\newcommand{\AuthorEmail}{research@niklas.id}
\newcommand{\AuthorID}{0009-0003-0572-2408}
\newcommand{\Affiliation}{Independent Researcher}
\newcommand{\Keywords}{Reaction-diffusion systems, mass conservation, finite-time blow-up, Neumann heat kernel}
\newcommand{\MSC}{Primary 35K57, secondary 35B44, 35B45 and 35K51}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,hmargin=30mm,top=27mm,bottom=29mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,fancyhdr}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\AuthorName},
            pdfsubject={\PaperSubject},pdfkeywords={\Keywords}}
\ifdefined\pdftrailerid
  \pdftrailerid{}
\fi
\ifdefined\pdfinfoomitdate
\fi

\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\TitleBlock}[1]{%
  \thispagestyle{plain}
  \begin{center}
    {\LARGE\bfseries #1\par}
    \vspace{0.85em}
    {\large\AuthorName\par}
    \vspace{0.2em}
    {\small\Affiliation\par}
    {\small\href{mailto:\AuthorEmail}{\texttt{\AuthorEmail}}\quad
      \href{https://orcid.org/\AuthorID}{ORCID \AuthorID}\par}
    \vspace{0.45em}
    {\small\PaperDate\par}
    {\small\itshape\RevisionNote\par}
  \end{center}%
}
\newcommand{\Classifications}{%
  \par\smallskip
  \noindent\textit{Keywords.} \Keywords.\par
  \noindent\textit{2020 Mathematics Subject Classification.} \MSC.\par
  \smallskip
  \noindent{\small
  \hyperref[proof-checks]{Proof checks, p.~\pageref*{proof-checks}}\qquad
  \hyperref[ai-use]{Contributions and use of AI, p.~\pageref*{ai-use}}\par}
}

\newcommand{\R}{\mathbb R}
\newcommand{\Om}{\Omega}
\newcommand{\Ga}{\mathcal G}
\newcommand{\LL}{\mathcal L}
\newcommand{\indicator}{\mathbf 1}
\newcommand{\calI}{\mathcal I}
\newcommand{\cyl}{\mathcal C}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\asym}{\asymp}

\begin{document}
\TitleBlock{A sharp growth criterion for boundedness\\in a conservative reaction-diffusion system}
\begingroup
\small
\noindent\textbf{Abstract.}
A reactant of concentration $c$ is converted into a product that
diffuses $a>1$ times as fast. In a closed vessel the total mass
stays constant. Can the product concentration still become infinite
at one point in finite time?
Let $v$ be the product concentration. We consider nonnegative,
locally Lipschitz rates $f(c,v)$ that vanish at $c=0$ and grow at
most like $1+F(v)$ for bounded $c$. Here $F$ is finite, nonnegative,
nondecreasing and unbounded. When do all such rates give solutions
that stay uniformly bounded in time for bounded nonnegative data
on every smooth bounded domain with reflecting boundaries?
Write $B(v)=\log(1+F(v))$. In dimension $n$ the necessary and
sufficient condition is divergence of
$\int^\infty [v/(B(v)(\log B(v))^{n/2})]^{a-1}\,dv$.
When the integral converges, we construct a smooth rate, nondecreasing
in both concentrations, that causes blow-up on a ball while the
reactant stays bounded away from zero. The construction recovers the
rate from two heat potentials generated by a contracting shell.
For $a=2$ and $F(v)=\exp(v^2)$ the guarantee holds in dimensions
one and two and fails in every higher dimension. The example uses
a rate chosen under the bound. The test alone does not determine
the behavior of each rate when the integral converges.
\Classifications
\endgroup

\section{Can a finite stock produce an infinite peak?}

Consider a closed vessel in which one substance turns into another.
Both diffuse. If they diffuse at the same speed, their sum solves the
heat equation and neither concentration can exceed the initial maximum
of the sum. Now double the diffusivity of the product. The answer can
now depend on the dimension of the vessel.

Let $c$ denote the concentration of the reactant and $v$ that of the
product. In units in which the first diffusivity is one, the equations are
\begin{equation}\label{system}
 c_t=\Delta c-f(c,v),\qquad v_t=a\Delta v+f(c,v).
\end{equation}
We take $a>1$ and work on a smooth bounded domain $\Om\subset\R^n$
with zero normal derivatives, or on $\R^n$, with $n\ge1$.
On a bounded domain the spatial integral of $c+v$ is constant.
The maximum principle gives $0\le c\le M=\norm{c_0}_\infty$.
To control $v$ we must compare how the two heat equations propagate
the same conversion at different speeds.

Here is one consequence of the comparison. Suppose $a=2$ and the
rate grows at most like $\exp(v^2)$ for bounded $c$. In one or two
dimensions every such rate gives a uniform bound on a bounded
vessel. In three dimensions we can choose a rate under that cap for
which $v$ becomes infinite at the center of a ball in finite time.
The reactant remains available even there. The distinction between
an upper bound on the rate and an exact formula for it matters
throughout this paper.

\subsection{The growth test}

Let $c_0,v_0$ be bounded, measurable and nonnegative. Assume $f$ is
nonnegative and locally Lipschitz on the closed positive quadrant
and $f(0,v)=0$. An \emph{envelope} $F$ is a finite, nonnegative,
nondecreasing function on $[0,\infty)$, unbounded at infinity.
It may have jumps. On each strip $0\le c\le M$ suppose that
\begin{equation}\label{strip}
                  f(c,v)\le C_M(1+F(v)).
\end{equation}
Only the strip reached from the initial data enters the estimates.
Write
\[
 m=\frac n2,\qquad \beta=1-\frac1a,\qquad \gamma=\frac1\beta,\qquad
 B(v)=\log(1+F(v)).
\]
Starting far enough out that $B(v)>\ee$, put
\begin{equation}\label{test}
           \calI(F)=\int^\infty
        \left(\frac{v}{B(v)(\log B(v))^m}\right)^{a-1}\dd v .
\end{equation}

\begin{theorem}[Universal growth test]\label{main}
If $\calI(F)=\infty$, every solution of \eqref{system}
under \eqref{strip} is global and uniformly bounded in time on each
fixed smooth bounded Neumann domain. On $\R^n$ it is global and
bounded on every finite time interval.

If $\calI(F)<\infty$, on the unit ball with Neumann boundary conditions
and, separately, on $\R^n$, there are smooth bounded nonnegative data
and a smooth autonomous law satisfying
\begin{equation}\label{sharp}
        0\le f(c,v)\le \min(1,c)F(v)
\end{equation}
for which $c$ stays bounded and bounded away from zero while
$v(t,0)\to\infty$ at a finite time. The law can be chosen nondecreasing
in both arguments, with $f_c,f_v>0$ for all $c>0$ and all sufficiently
large $v$. On each bounded $c$-strip it then also satisfies
$f(c,v)\ge k_M c$ at high $v$, for some $k_M>0$.
\end{theorem}

The second part disproves a guarantee over all domains by using a ball.
It does not prescribe the domain or the rate in advance.
For uniform bounds over infinite time on $\R^n$, Theorem~\ref{whole}
gives two sufficient conditions, one on the initial reactant and one
on the rate.

We use mild solutions bounded on compact subintervals of their
lifetime. For clarity, one can truncate the rate on a rectangle
larger than the range of the initial data. Add a common linear damping
to the two heat operators and compensate for it in the source terms.
Since $f(0,v)=0$, a damping coefficient above the Lipschitz constant
on the rectangle makes both new sources nonnegative there. The
integral equations give a contraction on bounded functions taking
values in the rectangle for a short time. This works for measurable
data because it does not require norm continuity of the heat evolution
at zero. The time step depends only on the rectangle and the rate
there, which gives continuation as long as both concentrations stay
bounded. At positive times heat regularization gives local H\"older
continuity and then classical solutions up to the smooth boundary.

\begin{corollary}[The logarithmic correction]\label{crit}
Suppose $B(v)\asym v^\gamma/(\log v)^p$ at infinity, where
$\asym$ means bounds above and below by fixed positive multiples.
The guarantee on all smooth bounded Neumann domains holds precisely for
\begin{equation}\label{p}
                         p\ge m-\frac1{a-1}.
\end{equation}
For $a=2$ and $\alpha\ge1$, the rate $c^\alpha\exp(v^2)$ therefore
gives uniform bounds in dimensions one and two, also on $\R^n$.
\end{corollary}

\begin{proof}
The integrand is comparable to
$v^{-1}(\log v)^{(p-m)(a-1)}$. In the stated example $p=0$, and
the power of $c$ satisfies the second condition of Theorem~\ref{whole}.
\end{proof}

For $B(v)\asym v^b$, the two strict ranges are simpler.
The integral diverges for $0<b<\gamma$ and converges for $b>\gamma$.
At equality even a second logarithm can matter. Suppose that
$B(v)\asym v^\gamma(\log v)^{-p}(\log\log v)^{-\nu}$ and
$p=m-1/(a-1)$. The substitution $s=\log\log v$ reduces
\eqref{test}, up to constant factors, to
$\int^\infty s^{\nu(a-1)}\dd s$. It diverges exactly when
\begin{equation}\label{twolog}
                         \nu\ge-\frac1{a-1}.
\end{equation}
The integral tests at both endpoints are also checked in Lean.
Table~\ref{dimensions} gives the first transition for $a=2$.

\begin{table}[htbp]
\centering
\caption{The cap $\exp(v^2)$ with product diffusivity two.
The test integrals omit fixed factors. The last column gives the conclusion of the integral test for
the specified rate with $\alpha\ge1$. All statements refer to
smooth bounded reflecting domains.}
\label{dimensions}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Dimension & Integral at infinity & All rates under the cap
  & $c^\alpha\exp(v^2)$\\
\midrule
$1$ & $\int \dd v/(v\sqrt{\log v})$ & Bounded & Bounded\\
$2$ & $\int \dd v/(v\log v)$ & Bounded & Bounded\\
$n\ge3$ & $\int \dd v/(v(\log v)^{n/2})$ & Blow-up possible & No conclusion\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Earlier results and the question at equality}

The two heat potentials are familiar from thermal ignition
models~\cite{CX,HLV}. In the whole space Leontev and Ryzhik
\cite[Theorem~1.1 and Lemma~2.1]{LR} used the loss of reactant
to control product reactions with subexponential growth. Wang
\cite[Theorem~1.1 and Sections~2--4]{Wang} obtained a uniform bound
for product reactions with growth below the critical power
in the exponential, using a split of the source and an iteration in
regions of high temperature. Both results concern $f(c,v)=c\,g(v)$
with $\liminf_{v\to\infty}g(v)>0$. Douaifia and Abdelmalek
\cite[Theorems~2.1 and 2.3, Section~7]{DA} treated general upper
bounds on strips in smooth bounded convex domains. Their heat
potential estimate yields the strict range $b<\gamma$ and they
leave the endpoint open. Their integral criterion in
\cite[Theorem~5.1]{DAlyap} tests the existence of Lyapunov
densities. Here the question is when the solutions themselves
stay bounded for every rate under the cap.

The construction in the other direction also has precedents.
Herrero, Lacey and Vel\'azquez
\cite[pp.~220--221 and Proposition~4.2]{HLV} used a contracting
shell, a Gaussian projection and a frozen profile in their analysis
of ignition. Their proposed separated rate in (4.50) and (4.51)
has a sharply localized reactant factor and double exponential
growth in temperature. Our construction allows the dependence
on the two concentrations to be coupled. It leaves that specific
proposal open.

Pierre and Schmitt~\cite{PS,PS23} constructed blow-up examples under
mass dissipation. In particular, they recovered reactions from given
profiles in \cite[proof of Lemma~3.2, equations (31)--(35)]{PS23}.
Their Neumann examples in \cite[Theorem~2.3]{PS23} allow dependence
on time and position. Tanaka~\cite[Theorem~1.3]{Tanaka} obtains
finite-time blow-up in one space dimension with exact mass conservation.
His construction uses a reversible network of fourteen species with
detailed balance.

Here one nonnegative function of the two
concentrations acts with opposite signs in the two equations.
It must respect a prescribed envelope while the donor stays bounded
and strictly positive. In dimension one, the positive reaction in
our examples exceeds the polynomial growth condition (A4) of
Yang et al.~\cite[Theorem~1.1]{Yang}.

Pierre~\cite[Section~7, Problem~3]{Pierre} asks in particular about
$c^\alpha\exp(v^2)$. Section~\ref{calibrate} shows how close the
constructed law can come to that form on a logarithmic scale.
Section~\ref{limits} explains the remaining gap and compares the
examples with two preprints that state unrestricted bounds.

\subsection{Why the same test enters both proofs}

Think of a conversion at time $T-s$ as having age $s$ when we
observe the product at time $T$. A source far from the observation
point can send appreciable product there while using little of
the reactant near that point. The ratio of the two free heat
kernels at displacement $y$ is
\[
       a^{-m}\exp\left(\frac{\beta |y|^2}{4s}\right).
\]
This ratio is unbounded, but it costs reactant to exploit it
at many ages. In Section~\ref{positive} we sum that cost across
scales and then rule out a large contribution from the youngest
ages by an argument on nested cylinders. Section~\ref{infinite}
controls the more distant past in the whole space.

When the cost is summable we reverse the comparison. In
Section~\ref{construct} we choose the radius of a contracting
source so that the product accumulates at the center while the
reactant loss stays finite. This gives a source as a function
of space and time. The difficult step is to recover its value
from the two local concentrations alone. Section~\ref{reconstruct}
does this by proving that the relevant map is invertible and
extending the recovered law past the edges of its image.

\subsection{A discrete form of the test}

Define $H(s)=\inf\{v\ge0:B(v)\ge s\}$. Then
\begin{equation}\label{series}
 \calI(F)=\infty\quad\Longleftrightarrow\quad
     \sum_{k\gg1}\left(\frac{H(2^k)}{2^{k\beta} k^{m\beta}}\right)^a=\infty .
\end{equation}
Indeed, $H(s)^a=\int_0^\infty av^{a-1}\indicator_{\{B(v)<s\}}\dd v$,
since the endpoint of the interval has zero measure. Integrate in
$s$ against $s^{-a}(\log s)^{-m(a-1)}$ from a fixed large value.
The tail of this weight from $z$ to infinity is comparable to
$z^{1-a}(\log z)^{-m(a-1)}$. Tonelli's theorem thus gives
\eqref{test} up to fixed factors and a finite initial contribution.
On dyadic intervals monotonicity of $H$ bounds the same integral
between two shifted copies of the series. Multiplication of $1+F$
by a fixed positive constant leaves convergence unchanged.
In the upper bound we can therefore replace the envelope by
$\max(1,C_M)(1+F)$ and write $q=f(c,v)\le F(v)$.

\section{The upper bound at the endpoint}\label{positive}

Write $S_d(t)=\exp(dt\Delta)$ for the heat semigroup with the prescribed
boundary condition and $p_t(x,y)$ for the kernel of $S_1(t)$. Set
\[
 P_d q(t,x)=\int_0^t S_d(t-s)q(s,\cdot)(x)\dd s,\qquad
 \Ga_t(z)=(4\pi t)^{-m}\exp(-|z|^2/(4t)).
\]
On each compact interval of existence the source $q=f(c,v)$ is bounded.
None of the estimates below depends on this provisional bound.
Duhamel's formula gives $c=S_1(t)c_0-P_1q$ and $v=S_a(t)v_0+P_aq$.
With $M=\norm{c_0}_\infty$, $M_0=\norm{v_0}_\infty$ and the chosen
envelope, we have
\begin{equation}\label{hyp}
 0\le P_1q\le M,\qquad P_aq\le v\le M_0+P_aq,\qquad 0\le q\le F(v).
\end{equation}
We assume $M>0$, since otherwise $q=0$.

Fix a target $(T,x)$ in this interval. A source at time $T-s$ has
\emph{age} $s$ at the target. Extend $q$ by zero to negative times and put
\[
 \dd\mu=q(T-s,y)\dd y\dd s,\qquad
 W_b=W_b(T,x)=\int_{s\ge b}p_{as}(x,y)\dd\mu .
\]
We first use the bound on $P_1q$ to estimate $W_b$ at many scales
simultaneously. The growth assumption will then let us choose just one
scale at which the younger sources also have bounded potential.
The constants $C$ in inequalities may change between occurrences
and depend on $n$, $a$ and the fixed domain. In Gaussian bounds
we use $D\ge1$ for a variance factor, independent of the prefactor
$C$. We may enlarge $D$ by changing $C$.

\subsection{Energy and local mass}

\begin{lemma}\label{energy}
Let $0\le g\le q$ be measurable on the time interval $[0,T]$.
In $\R^n$ assume also that $g$ has bounded spatial support. Then
\begin{equation}\label{energyid}
                         \int gP_ag\le aM\int g ,
\end{equation}
where both integrals are over the full spatial domain and $0<t<T$.
For $0<b\le1$ and $L\ge0$,
\begin{equation}\label{mass}
 \int_{0<s\le b,\,|x-y|\le L\sqrt b}\dd\mu
                  \le CM(1+L)^n b^m .
\end{equation}
In $\R^n$ this mass estimate holds for every $b>0$. On a bounded domain
the total source mass up to $T$ is at most $M|\Om|$.
\end{lemma}

\begin{proof}
Set $u_d=P_dg$. Testing its equation against $u_d$ gives
\[
 E_d=\int gu_d=\tfrac12\norm{u_d(T)}_2^2+d\int|\nabla u_d|^2 .
\]
Test each equation against the other solution and add. This gives
\[
 E_1+E_a=\int u_1(T)u_a(T)+(1+a)\int\nabla u_1\cdot\nabla u_a
         \le\frac{1+a}{\sqrt a}\sqrt{E_1E_a}.
\]
Indeed, apply Cauchy--Schwarz to the pairs
$(u_d(T)/\sqrt2,\sqrt d\,\nabla u_d)$, using $2\le(1+a)/\sqrt a$
for the terminal terms. Squaring yields
$(aE_1-E_a)(E_1-aE_a)\le0$, so $E_a\le aE_1$ since $a>1$.
Now $u_1\le P_1q\le M$ gives \eqref{energyid}.
These identities extend from smooth sources by $L^2$ approximation.
Restricting the source leaves the heat operator on the full domain.

The Neumann kernel is symmetric and conserves mass. On a smooth bounded
domain it satisfies
\[
  p_s(x,y)\le C\Ga_{Ds}(x-y),\qquad 0<s\le1 .
\]
This follows from Choulli, Kayser and Ouhabaz
\cite[Theorem~1.1]{CKO}. Indeed, balls of radius $r\le1$
centered in the closure meet the domain in volume at least $c_\Om r^n$,
and the polynomial prefactor in their bound can be absorbed into a
wider Gaussian. At positive times the kernel is continuous up to the
boundary, so the estimate there follows by taking limits from the
interior. In free space the estimate holds at all ages.

Integrate $P_1q(T,\cdot)$ over the intersection of the domain with
the ball of radius $(L+C_0)\sqrt b$ about $x$. For each source point in
\eqref{mass}, the Gaussian tail bounds the escaping kernel mass by
$1/2$ if $C_0$ is large enough. The integral is at most $M$ times the
volume of this ball. This proves \eqref{mass}. Integration over the
whole bounded domain gives the total mass bound.
\end{proof}

A consequence used below is
\begin{equation}\label{block}
 \int_{b/\ee<s\le b}\Ga_{Ds}(x-y)\dd\mu\le CM
                              \qquad(D\ge1)
\end{equation}
for the same range of $b$, uniformly in $D$. Indeed, on the annulus
$j\sqrt{Db}\le|x-y|<(j+1)\sqrt{Db}$, \eqref{mass} gives the bound
\[
 CM D^{-m}\big(1+(j+1)\sqrt D\big)^n\exp(-j^2/4).
\]
Since $2m=n$, the sum over $j\ge0$ is bounded independently of $D$.

\subsection{The leading Gaussian terms at the boundary}

The exponent in the Gaussian comparison determines the power in the
growth test. Douaifia and Abdelmalek \cite[Remark~3.3 and Lemma~3.4]{DA}
allow a small loss in this exponent in the strict power range. At the
endpoint we retain the exact Gaussians and estimate the error separately.
In $\R^n$ we simply have $p_s(x,y)=\Ga_s(x-y)$.

\begin{lemma}\label{images}
On a smooth bounded domain let $\chi_y$ indicate a sufficiently small
fixed inner normal tube of the boundary. For $y$ in this tube let $y^*$
be its normal reflection. Then for $0<s\le1$,
\begin{equation}\label{reflect}
 \left|p_s(x,y)-\Ga_s(x-y)-\chi_y\Ga_s(x-y^*)\right|
                        \le C\sqrt s\,\Ga_{Ds}(x-y).
\end{equation}
The reflected term is omitted outside the tube. No convexity assumption
is needed.
\end{lemma}

\begin{proof}
Start with interior points $x,y$. In the tube write $y=P-d\nu(P)$
and $y^*=P+d\nu(P)$, where $\nu$ is the outward unit normal.
The distance from $y^*$ to the closed domain is $d$, so
$|x-y|\le3|x-y^*|$. For $z$ on the boundary, smoothness and compactness give
\[
 |(z-P)\cdot\nu(z)|+|(z-P)\cdot\nu(P)|\le C|z-P|^2 .
\]
Thus both $|z-y|^2$ and $|z-y^*|^2$ are comparable to $|z-P|^2+d^2$
in a sufficiently small tube, and they differ by at most $Cd|z-P|^2$.

Let $K_h(z,y)$ be the sum of the free kernels in \eqref{reflect}.
In its outward derivative the terms containing $d\,\nu(P)\cdot\nu(z)$
multiply a difference of Gaussians. Applying the mean value theorem to
the exponential gives
\[
 |\partial_{\nu_z}K_h(z,y)|
 \le C\left(\frac{|z-P|^2}{h}+\frac{d^2|z-P|^2}{h^2}\right)
                 \Ga_{Dh}(z-y)
 \le C'\Ga_{D'h}(z-y).
\]
Outside the tube the single Gaussian satisfies the last bound by the
fixed distance of $y$ from the boundary.

Differentiate $\int_\Om p_{s-h}(x,z)K_h(z,y)\dd z$ in $h$.
Green's formula and the Neumann condition give
\[
 K_s(x,y)-p_s(x,y)
 =\int_0^s\!\!\int_{\partial\Om} p_{s-h}(x,z)
                          \partial_{\nu_z} K_h(z,y)\dd S_z\dd h .
\]
At $h=0$ only the direct kernel contributes initial mass in the domain.
To justify integration up to both endpoints, use the preceding Gaussian
bounds with a common enlarged variance. Their product factors as
$\Ga_{Ds}(x-y)$ times a Gaussian in $z$ of time $Dh(s-h)/s$.
Its surface integral is at most $C[h(s-h)/s]^{-1/2}$, since a ball of
radius $r$ meets the boundary in surface measure at most $Cr^{n-1}$.
For $n=1$ use counting measure. Since
$\int_0^s[h(s-h)/s]^{-1/2}\dd h=\pi\sqrt s$, this proves
\eqref{reflect}.
Boundary values follow by continuity.
\end{proof}

For fixed $a>1$ the same comparison at time $as$ holds up to $s=1$
with adjusted constants. On $1/a\le s\le1$ all kernels are bounded
and the error bound follows by compactness.

\subsection{Summability over ages}

Assume $W_1\le A$ uniformly over the targets under consideration.
On a bounded domain one can take $A=CM|\Om|$ by the mass bound and
the semigroup property at ages above one. In $\R^n$ one may take
$A=CM(1+\log_+T_0)$ for $T\le T_0$ by \eqref{block}.
Section~\ref{infinite} gives conditions for a bound independent of $T_0$.

\begin{lemma}\label{sumlemma}
For every such target,
\begin{equation}\label{summ}
       \sum_{k\ge1}\left(\frac{W_{\exp(-2^k)}}{2^{k\beta}k^{m\beta}}\right)^a
                             \le C (M+A)^a .
\end{equation}
Only the slow potential bound $P_1q\le M$ and the stated bound on
$W_1$ are needed for a nonnegative source.
\end{lemma}

\begin{proof}
By homogeneity take $M=1$. We add the term $W_1$ at the end.
For $k\ge1$ put $N=2^k$ and let
$J_k=[\exp(-N),\exp(-N/2))$. This group contains $N/2$ unit intervals
in $-\log s$. Write $I_k=\int_{s\in J_k}p_{as}(x,y)\dd\mu$ and set
\[
 \eta_k=2^{-k}+\int_{s\in J_k}K_s(x,y)\dd\mu ,
\]
using just the free kernel for $K_s$ in $\R^n$.
On a unit logarithmic interval with upper age $b$, \eqref{block} bounds
the integrated error in \eqref{reflect} by $C\sqrt b$. Summing gives
$\sum_k \eta_k\le C$ by disjointness and $P_1q\le1$.
The corresponding error for the fast kernel on $J_k$ is at most
$C\exp(-N/4)$.

We split each Gaussian according to distance, as in the cone
decomposition of Wang \cite[Proposition~2.1]{Wang}. Here the splitting
radius depends on the slow potential in the group. For either $z=y$
or $z=y^*$ put $\xi=|x-z|^2/(4s)$. For $R\ge a$ we have
\[
 \Ga_{as}(x-z)\le
 \begin{cases}
 a^{-m}\exp(\beta R)\Ga_s(x-z), & \xi\le R,\\
 C R^m\exp(-R/a)\Ga_{Rs}(x-z), & \xi>R .
 \end{cases}
\]
Indeed the ratio in the second line is
$(R/a)^m\exp[-(1/a-1/R)\xi]$ before estimation.
By \eqref{block} the wider Gaussian costs at most $C$ per unit
logarithmic interval. For the image use
$\Ga_{Rs}(x-y^*)\le 9^m\Ga_{9Rs}(x-y)$.
Consequently
\[
 I_k\le C\left(\exp(\beta R)\eta_k+N R^m\exp(-R/a)+\exp(-N/4)\right).
\]
To balance the first two terms, put $U=\log(N/\eta_k)$ and
$R=U+m\log U$. For all sufficiently large $k$, the bounds
$2^{-k}\le \eta_k\le C$ give $R\asym U\asym k$ and $R\ge a$. Then
\[
 \exp(\beta R)\eta_k=N^\beta U^{m\beta}\eta_k^{1/a},
 \qquad NR^m\exp(-R/a)\asym N^\beta U^{m\beta}\eta_k^{1/a}.
\]
The lower bound on $\eta_k$ also absorbs the exponentially small error.
Hence
\begin{equation}\label{group}
                   I_k\le C N^\beta k^{m\beta} \eta_k^{1/a}.
\end{equation}
Increasing $C$ covers the finitely many early groups by \eqref{block}
and the coarse Gaussian estimate.

The ages between $\ee^{-1}$ and $1$ cost at most $C$. Thus
\[
 \frac{W_{\exp(-2^k)}-W_1}{2^{k\beta}k^{m\beta}}
 \le C2^{-k\beta}+C\sum_{i=1}^k 2^{-(k-i)\beta} \eta_i^{1/a}.
\]
Since $\sum_i \eta_i\le C$ and $(2^{-j\beta})_{j\ge0}\in\ell^1$,
Young's convolution inequality bounds the right side in $\ell^a$.
Restoring the factor $M$ gives a bound of $CM$ for the norm of the
left side. The normalized $W_1$ term has norm at most $CA$, proving
\eqref{summ}.
\end{proof}

\subsection{How far can the older potential vary?}

We will compare nearby points with the same target $(T,x)$.
Let $0<b\le1/4$, $0\le\sigma\le b$, $t=T-\sigma\ge0$ and
$|z-x|\le\sqrt b$. Then
\begin{equation}\label{oldshift}
 \left|\int_{s\ge2b}p_{a(s-\sigma)}(z,y)\dd\mu-W_b(T,x)\right|
 \le CM .
\end{equation}
In $\R^n$ the estimate holds for every $b>0$.

Indeed, the omitted target ages $[b,2b]$ cost at most $CM$ by
\eqref{block} and the coarse Gaussian bound. For $2b\le s\le1$ compare
the two kernels using \eqref{reflect}. The direct and reflected source
locations stay fixed as the observation point moves. Along the segment
from $(T,x)$ to $(t,z)$ the ages lie between $s/2$ and $s$.
The spatial and time derivatives of a free kernel at these ages cost
at most $Cs^{-1/2}\Ga_{Ds}(x-y)$ and $Cs^{-1}\Ga_{Ds}(x-y)$,
respectively. Here we used the displacement bound $\sqrt b\le\sqrt s$
and $|x-y|\le3|x-y^*|$ for the image. Only the free terms are
differentiated, so the segment may leave the domain. The two errors
in \eqref{reflect} cost at most $C\sqrt s\,\Ga_{Ds}(x-y)$. The total
pointwise difference is therefore bounded by
\[
 C\left(\sqrt{b/s}+b/s+\sqrt s\right)\Ga_{Ds}(x-y).
\]
Each of these three factors has a bounded sum over unit logarithmic
intervals between $2b$ and $1$, so \eqref{block} applies. On a bounded
domain the remaining ages $s\ge1$ cost $CM$ by the total mass bound,
since $s-\sigma\ge3/4$. In free space the derivative estimates apply
for all $s\ge2b$, with no $\sqrt s$ error. This proves \eqref{oldshift}.

A spatial gap also gives a bound when the age at the new point
approaches zero. For any fixed $\lambda>0$,
\begin{equation}\label{outeryoung}
 \int_{\substack{\sigma<s\le b\\ |z-y|\ge\lambda\sqrt b}}
       p_{a(s-\sigma)}(z,y)\dd\mu\le C_\lambda M
\end{equation}
in the same range of $b$. Indeed, maximizing the Gaussian over lags in
$(0,b]$ at this separation gives
$C_\lambda b^{-m}\exp(-|z-y|^2/(Cb))$. Summing over annuli of width
$\sqrt b$ about $z$ gives \eqref{outeryoung} by \eqref{mass} at $(T,z)$.

\subsection{Excluding a large contribution from recent sources}

Here the condition $q\le F(v)$ enters. A short time interval limits
the contribution from points where $v$ is moderate. Where $v$ is
large, the source must sustain a large potential of its own.
The energy estimate then forces the mass of that source to decrease
on nested cylinders.

\begin{lemma}\label{exclude}
For fixed $M,M_0,a,n$ and domain there are constants $L_*,C$ such that
if $0<b\le1/4$ and
\[
       L\ge L_*,\qquad W_b\le L/4,\qquad bF(L)\le1 ,
\]
then $P_aq(T,x)\le W_b+C$. The constants are independent of the bound
on $W_1$.
\end{lemma}

\begin{proof}
Write $\cyl(r)=\{T-rb<t\le T,\ |z-x|<r\sqrt b\}$, intersected with
the spatial domain and $t>0$. At any point in $\cyl(3/4)$ the
contribution from outside $\cyl(1)$ is at most $W_b+CM$.
Indeed, \eqref{oldshift} covers target ages $s\ge2b$. At ages
$b\le s\le2b$ the lag at the new point is at least $b/4$, so the
coarse Gaussian bound and \eqref{mass} give $CM$. For younger exterior
sources use \eqref{outeryoung} with $\lambda=1/4$.

Inside $\cyl(1)$ keep only the source $g=q\indicator_{\{v\ge L\}}$,
setting it to zero outside. The discarded part in the cylinder
contributes at most $bF(L)\le1$ since the heat semigroup preserves
constants. Put
\[
 r_i=\tfrac12+2^{-i-1},\qquad g_i=g\indicator_{\cyl(r_i)},\qquad
 \mu_i=\int g_i,\qquad \theta=2aM/L .
\]
By \eqref{mass}, $\mu_0\le CMb^m$. We prove by induction that
$\mu_i\le\theta^i\mu_0$. Take $L_*\ge 2^{n+2}aM$ so that
$2^n\theta\le1/2$.

Assume the bound through $i$. For a point in $\cyl(r_{i+1})$ and a
contributing source in the shell of $g_j-g_{j+1}$ with $0\le j<i$,
the time separation is at least $2^{-j-3}b$ or the spatial separation
is at least $2^{-j-3}\sqrt b$, since $r_{j+1}-r_{j+2}=2^{-j-3}$.
The time gap bounds the kernel by $C2^{mj}b^{-m}$. With a spatial gap,
maximizing over the lag gives $C2^{nj}b^{-m}$. The shells together
therefore contribute at most
\[
 Cb^{-m}\sum_{j<i}2^{nj}\mu_j
 \le CM\sum_{j<i}(2^n\theta)^j\le CM .
\]
Almost everywhere on $\{g_{i+1}>0\}$ we have $v\ge L$. Subtracting
the initial term, the exterior sources, the discarded part and the
preceding shells in \eqref{hyp} gives
\[
 P_a g_i\ge L-M_0-W_b-CM-1\ge L/2
\]
after increasing $L_*$. Since $0\le g_{i+1}\le g_i$,
Lemma~\ref{energy} gives
\[
 \tfrac L2\mu_{i+1}\le\int g_{i+1}P_ag_i\le\int g_iP_ag_i\le aM\mu_i .
\]
This proves the induction. The intersection of the cylinders now has
zero $g$-mass. At the target the same geometric sum bounds the
contribution from all the shells. Adding the exterior and discarded
parts proves the claim.
\end{proof}

\subsection{Completion of the upper bound}

Set $b_k=\exp(-2^k)$ and $L_k=\tfrac12 H(2^{k-1})$. For all sufficiently
large $k$ we have $L_k\ge L_*$ and $B(L_k)<2^{k-1}$, since
$L_k<H(2^{k-1})$. Thus $b_kF(L_k)\le1$ even if $F$ has jumps.
When \eqref{test} diverges, shifting the index in \eqref{series} gives
\[
 \sum_{k\gg1}\left(\frac{L_k}{2^{k\beta}k^{m\beta}}\right)^a=\infty .
\]
Choose a finite consecutive set of these indices for which the sum
exceeds $4^a$ times the upper bound in \eqref{summ}. At each target
at least one of the chosen indices satisfies $W_{b_k}\le L_k/4$,
since otherwise \eqref{summ} would fail. Lemma~\ref{exclude} gives
$P_aq(T,x)\le L_k/4+C$. The index can vary with the target, but the
finite set is fixed.

The resulting bound on $v$ is independent of the provisional source
norm. If the maximal time were finite, we could restart at a regular
time close enough to it. The uniform bound gives a common positive
lifespan for the restarted solutions, extending the solution past
that time. This proves the first implication of
Theorem~\ref{main} on bounded domains and on each finite time interval
in $\R^n$. In the latter case the bound is uniform for all time
whenever the estimate on $W_1$ is independent of the time horizon.

\section{Large ages on the whole space}\label{infinite}

For $t\ge\ee^\ee$ put
$\Psi(t)=[\log t\,(\log\log t)^m]^\beta$.
In $\R^n$ the reactant can have infinite total mass. We give two
sufficient conditions for controlling the contribution from ages above
one. The first uses decay of the freely diffusing reactant. The second
uses consumption in a region where the product concentration is high.

\begin{theorem}\label{whole}
On $\R^n$, under the divergent test of Theorem~\ref{main}, the solution
is uniformly bounded in time if either of the following holds.
\begin{enumerate}
\item The initial reactant satisfies
$\sup_{t\ge\ee^\ee}\Psi(t)\norm{S_1(t)c_0}_\infty<\infty$.
\item For $M=\norm{c_0}_\infty>0$, there are constants $K,\vartheta>0$
such that for all sufficiently small $\delta>0$,
\begin{equation}\label{floor}
  \inf_{\delta\le c\le M,\, v\ge\vartheta} f(c,v)
       \ \ge\ \exp\left(-\frac{K\delta^{-\gamma}}{(\log(1/\delta))^m}\right).
\end{equation}
\end{enumerate}
In particular the first condition holds for bounded
$c_0\in L^p(\R^n)$ with $1\le p<\infty$. The second holds if
$f(c,v)\ge k c^\alpha$ on the indicated strip at high $v$, for any
fixed $k>0$ and $\alpha\ge1$.
\end{theorem}

\begin{proof}
It suffices to bound $W_1$ uniformly in $(T,x)$. First we derive a
comparison for a nonnegative source $g$ satisfying $P_1g\le D$ up to
time $T$. For $b\ge\ee^\ee$,
\begin{equation}\label{cutbound}
 \int_1^b\int_{\R^n}\Ga_{as}(x-y)g(T-s,y)\dd y\dd s
                       \le C D\Psi(b).
\end{equation}
Indeed, extend $g$ by zero to negative times and rescale it to
\[
 \widehat g(\tau,z)
   =b\,g(T-b+b\tau,x+\sqrt b\,z)\indicator_{[0,1-1/b]}(\tau),
 \qquad 0\le\tau\le1 .
\]
Then $P_1\widehat g\le D$ by positivity and heat scaling.
The rescaled potential has no contribution from ages above one.
Choose $2^k\in[\log b,2\log b]$, so that $\exp(-2^k)\le1/b$.
At $(1,0)$ the single term with index $k$ in \eqref{summ} thus bounds
the left side of \eqref{cutbound} by $CD2^{k\beta}k^{m\beta}$.
This proves \eqref{cutbound} since $k\asym\log\log b$.

\smallskip
\noindent\emph{Decay of the initial reactant.}
A related smoothed comparison appears in Leontev and Ryzhik
\cite[Lemma~2.1]{LR}. Here we restart the reactant equation at $T/2$.
The slow potential of the source after that time is bounded by
$\norm{c(T/2)}_\infty\le\norm{S_1(T/2)c_0}_\infty$.
For $T/2\ge\ee^\ee$, apply \eqref{cutbound} with $b=T/2$ to this
restricted source. The first condition bounds the result, and ages
from $T/2$ to $T$ cost $CM$ by \eqref{block}. Bounded $T$ is covered
by Section~\ref{positive}. For $c_0\in L^p$ the heat kernel gives
$\norm{S_1(t)c_0}_\infty\le Ct^{-m/p}\norm{c_0}_p$, as required.

\smallskip
\noindent\emph{Consumption at high product concentrations.}
The use of reactant depletion in a hot cylinder follows Leontev and
Ryzhik \cite[Lemma~3.1 and \S3.2]{LR} and Wang \cite[\S4]{Wang}.
We choose the cylinder at a single scale determined by the target.

Fix $D_0=\vartheta+C_0 M$ with $C_0$ sufficiently large. If $W_1>D_0$,
continuity in the lower age limit and $W_T=0$ give $1<b<T$ such that
$W_b=D_0$. By \eqref{oldshift} the contribution from target ages
$s\ge2b$ is at least $D_0-CM$ throughout the following cylinder.
Since the remaining contributions to $v$ are nonnegative, we obtain
\begin{equation}\label{hot}
 v\ge\vartheta\quad\text{on}\quad
 Q=\{(t,z):T-b\le t\le T,\ |z-x|\le\sqrt b\}.
\end{equation} For $b$ below any fixed threshold, \eqref{block} bounds the
ages between $1$ and $b$. We may therefore assume that $b$ exceeds
the thresholds used below.

Set $\delta=A_0/\Psi(b)$ with $A_0$ fixed. Since $\beta\gamma=1$,
\[
 \log(1/\delta)\sim\beta\log\log b,\qquad
 \frac{K\delta^{-\gamma}}{(\log(1/\delta))^m}
      =\big(KA_0^{-\gamma}\beta^{-m}+o(1)\big)\log b .
\]
Choose $A_0$ so that the leading coefficient is strictly below $1/2$.
For large $b$, \eqref{floor} now gives $q\ge b^{-1/2}$ wherever
$c\ge\delta$ in $Q$. By \eqref{mass},
\[
 |\{c\ge\delta\}\cap Q|\le b^{1/2}\int_Q q\le CM b^{m+1/2},
 \qquad
 \frac1{|Q|}\int_Q c\le\delta+CM^2 b^{-1/2}\le C\delta .
\]

Let $g$ equal $q$ on the last $b/4$ units of time in the ball of
radius $\sqrt b/4$ about $x$, and zero elsewhere. We claim that
$P_1g\le C\delta$ everywhere up to $T$. Choose a smooth cutoff
$0\le\chi\le1$ supported away from the bottom and sides of $Q$,
equal to one on the last $b/2$ in the ball of radius $\sqrt b/2$.
By rescaling a fixed cutoff we can take
$|\nabla\chi|\le Cb^{-1/2}$ and
$|\partial_t\chi|+|\Delta\chi|\le Cb^{-1}$. Then
\[
 (\partial_t-\Delta)(\chi c)
    =-\chi q+c(\partial_t\chi+\Delta\chi)
                   -2\operatorname{div}(c\nabla\chi).
\]
At points of the smaller cylinder supporting $g$, apply the free
heat representation, discard $-\chi c\le0$ when solving for
$P_1(\chi q)$, and move the divergence onto the kernel.
On the support of the cutoff derivatives, contributing sources are
separated from the observation point by at least $b/4$ in time or
$\sqrt b/4$ in space. The kernel and its spatial gradient are bounded
there by $Cb^{-m}$ and $Cb^{-m-1/2}$. The cutoff derivatives therefore
give
\[
  P_1g\le P_1(\chi q)\le Cb^{-m-1}\int_Q c\le C\delta .
\]
Before this time window $P_1g=0$. At an exterior point, projection onto
the closed ball of radius $\sqrt b/4$ decreases the distance to every
source point of $g$. The free Gaussian can only increase under this
projection, which proves the claim on all of $\R^n$.

Apply \eqref{cutbound} to $g$ at cost $C\delta\Psi(b)=CA_0$.
Ages in $[b/4,b]$ cost $CM$ by \eqref{block}. For ages below $b/4$,
the sources outside the smaller ball cost $CM$ by \eqref{outeryoung}
with $\sigma=0$, $z=x$ and $\lambda=1/4$. Adding $W_b=D_0$ gives a
uniform bound for $W_1$.
\end{proof}

\section{Designing a source when the test converges}\label{construct}

Assume $\calI(F)<\infty$. We seek a nonnegative source whose heat potential
stays bounded at diffusivity one and diverges at the origin at diffusivity
$a$. We must also be able to recover the source from the two potentials.
The first requirement determines how fast a spherical shell moves towards
the origin. The second determines how we continue its profile beyond the
shell.

Herrero, Lacey and Vel\'azquez used a contracting source and a frozen
similarity profile in the formal argument for
\cite[Proposition~4.2]{HLV}. Here we choose the shell using the full series
\eqref{series} and add a stationary outer source to control the inverse
map. We carry out the construction separately on $\R^n$ and on the unit
ball. The correction at the reflecting boundary changes the potentials
and can change the resulting law.

\subsection{Choice of scales}

Set the terminal time equal to zero. Write $r$ for the physical radius and
introduce
\begin{equation}\label{coords}
 t=-\exp(-\tau),\qquad x=\frac{r^2\exp(\tau)}4,\qquad
 \rho=\tau-\log x=-\log(r^2/4).
\end{equation}
From now on $x$ is a scalar radial coordinate, with $\rho=+\infty$ at
$r=0$. Unless indicated otherwise, a $\tau$ derivative holds $x$ fixed.
The parameter $\rho$ stays constant when we follow a fixed physical point.

For all large $k$, put
\[
 A_k=\left(\frac{H(2^{k+4})}{2^{k\beta}k^{m\beta}}\right)^a.
\]
The index shift by four leaves the series summable and gives room for the
envelope estimate in Section~\ref{reconstruct}. Take positive $b_k\to\infty$
so slowly that $\sum b_k A_k<\infty$. For instance, set $b_k=j$ between
successive indices at which the remaining mass is at most $2^{-j}$.
To distribute this mass smoothly over time, set, for $z\ge1$,
\begin{align}
 \ell(z)&=(4+z)^{-3/2}
      +\sum_{k\ge k_0} b_k A_k
         \exp\left(-\tfrac13\sqrt{1+(z-k\log2)^2}\right),\notag\\
 L&=\log\tau,\qquad R=R(\tau)=L+m\log L-\log\ell(L).\label{radius}
\end{align}
The function $\ell$ is positive, bounded and integrable. It satisfies
$\ell(z)\ge c b_kA_k$ for $|z-k\log 2|\le2$. Every summand $l$ satisfies
$|l'|\le l/2$ and $|l^{(j)}|\le C_j l$. Absolute summability gives
the same bounds for $\ell$.
The first term in $\ell$ prevents it from becoming too small. Hence, for
all sufficiently large $\tau$,
\begin{equation}\label{radiusreg}
 R=L+O(\log L),\qquad \frac1{2\tau}\le R'\le\frac2\tau,\qquad
          |R^{(j)}|\le C_j\tau^{-j}\quad (j\ge1).
\end{equation}

Choose $\kappa>6$ and a smooth function $\phi$ equal to $\exp(\kappa s)$
for $s\le-2$, positive for $s<1$, and zero for $s\ge1$. Let $\psi$ be
smooth and nondecreasing, zero for $s\le0$ and equal to $s$ for $s\ge1$.
Let $\theta$ be a smooth nondecreasing cutoff equal to zero on
$(-\infty,-1]$ and one on $[0,\infty)$. Define
\begin{align}
 \Phi_R(x)&=R\phi\big(\psi(x-R/2)-R/2\big)
                       +\frac{\theta(x-R)}{x},\label{shape}\\
 Q(\tau,x)&=\chi(\tau)\Phi_{R(\tau)}(x),\qquad
                q(t,r)=\exp(\tau)Q(\tau,x).\label{forcing}
\end{align}
The quotient is zero at $x=0$. The smooth switch $0\le\chi\le1$ vanishes
up to a sufficiently large $\tau_b$ and equals one from $\tau_b+1$
onwards. Set $Q=0$ before the switch, without evaluating $R$ there.
The profile is constant for $x\le R/2$. For $x\ge R/2+1$ its first term
is $R\phi(x-R)$. For $x\ge R+1$ after the switch, the physical source
is exactly $4/r^2$, independent of time.

The location $x=R(\tau)$ corresponds to the physical radius
$2\exp(-\tau/2)\sqrt{R(\tau)}$. This radius decreases to zero
by \eqref{radiusreg}, even though $R$ increases. Figure~\ref{fig:shell}
shows why a fixed positive radius eventually lies in the stationary tail.
\begin{figure}[htbp]
\centering
\begingroup
\small
\setlength{\unitlength}{1mm}
\begin{picture}(144,39)
  \newcommand{\radialaxis}[3]{%
    \put(#1,#2){\vector(1,0){51}}%
    \put(#1,#2){\circle*{1}}%
    \put(#1,#2){\makebox(0,0)[t]{\rule{0pt}{4.2mm}$0$}}%
    \put(#1,#2){\makebox(55,0)[r]{$#3$}}}
  \newcommand{\shellmark}[2]{%
    \put(#1,#2){\makebox(0,0){\rule{2.6mm}{3.8mm}}}}
  \newcommand{\fixedpoint}[2]{%
    \put(#1,#2){\circle{2.6}}%
    \put(#1,#2){\circle*{0.9}}}
  \put(47,36){\makebox(0,0){Physical radius}}
  \put(113,36){\makebox(0,0){Similarity coordinate}}
  \put(15,24){\makebox(0,0)[r]{Earlier}}
  \put(15,7){\makebox(0,0)[r]{Later}}
  \radialaxis{21}{24}{r} \radialaxis{87}{24}{x}
  \radialaxis{21}{7}{r}  \radialaxis{87}{7}{x}
  \shellmark{59}{24} \shellmark{35}{7}
  \shellmark{113}{24} \shellmark{118}{7}
  \fixedpoint{43}{24} \fixedpoint{43}{7}
  \fixedpoint{96}{24} \fixedpoint{131}{7}
  \put(43,29){\makebox(0,0){$r_0$}}
  \put(43,12){\makebox(0,0){$r_0$}}
  \put(113,29){\makebox(0,0){$R(\tau_1)$}}
  \put(118,12){\makebox(0,0){$R(\tau_2)$}}
\end{picture}
\endgroup
\caption{The same shell at two times, drawn schematically.
The bar marks $x=R(\tau)$ and the circle marks a fixed physical
radius $r_0$. As $\tau$ increases, the bar moves inward in $r$
but slowly outward in $x$. The point $r_0$ overtakes it in the
$x$ coordinate. After the switch, the preliminary source is
$4/r_0^2$ once $x\ge R+1$.}
\label{fig:shell}
\end{figure}

Let $U_d$ be the heat potential of $q$ with diffusivity $d\in\{1,a\}$
and zero past, with the Neumann condition on the ball. We use the same
symbol in physical and similarity coordinates, indicating the variables
when needed. A change of variables gives
\begin{equation}\label{OU}
 U_{d,\tau}=\LL_d U_d+Q,\qquad
 \LL_d=d\,x\partial_{xx}+(dm-x)\partial_x .
\end{equation}
On the full half-line the operator has invariant density $\pi_d$ and
cumulative distribution $\Pi_d$ given by
\[
 \pi_d(x)=\frac{x^{m-1}\exp(-x/d)}{d^m\Gamma(m)},\qquad
                 \Pi_d(x)=\int_0^x\pi_d(y)\dd y .
\]
Indeed $\pi_d\LL_d h=(d x\pi_d h')'$. For either domain use the full
half-line to define
\[
 g_d(\tau)=\int_0^\infty Q(\tau,x)\pi_d(x)\dd x,\qquad
                       G_d(\tau)=\int_{-\infty}^\tau g_d(s)\dd s .
\]

\begin{lemma}\label{masses}
As $\tau\to\infty$, $g_d\sim C_d R^m\exp(-R/d)$, where
\[
 C_d=\frac{\int_{-\infty}^1\phi(z)\exp(-z/d)\dd z}{d^m\Gamma(m)}>0,
 \qquad |g_d^{(j)}|\le C_j g_d\tau^{-j}\quad(j\ge1).
\]
In particular
\begin{equation}\label{scales}
 g_1\asym\ell(L)/\tau,\qquad
 g_a\asym\tau^{-1/a}L^{m\beta}\ell(L)^{1/a}.
\end{equation}
The function $G_1$ is bounded, $G_a\to\infty$, and for
$2^k\le\tau<2^{k+1}$ at large $k$,
\begin{equation}\label{dominate}
              G_a(\tau)\ge c b_k^{1/a} H(2^{k+4}).
\end{equation}
\end{lemma}

\begin{proof}
The contribution from $x\le R/2+1$ is $O(R\exp(-\kappa R/2))$.
Above this range substitute $z=x-R$ in the first term of \eqref{shape}.
After extracting $R^m\exp(-R/d)$ the factor $(1+z/R)^{m-1}$ is uniformly
bounded on the interval of integration. Dominated convergence gives $C_d$.
The term containing $\theta$ contributes $O(R^{m-2}\exp(-R/d))$.
Integrating the absolute values of any fixed number of $R$ derivatives
gives the same upper bounds, since the negative tail of $\phi$ is
exponential and the transition intervals have bounded length.
Now use \eqref{radiusreg} and substitute \eqref{radius} to obtain
\eqref{scales}.

Since $\dd L=\dd\tau/\tau$, the slow mean is integrable. For the fast
mean use $[2^{k-1},2^k]$, where $|L-k\log 2|\le\log 2$. Its contribution
alone is at least $c\,2^{k\beta}k^{m\beta}(b_k A_k)^{1/a}$, giving
\eqref{dominate}.
\end{proof}

\subsection{The physical boundary}

Write $\widetilde U_d$ for the free potential and $U_d=\widetilde U_d+E_d$,
with $E_d=0$ on $\R^n$. On the ball $E_d$ is a radial solution of the
homogeneous heat equation, smooth up to $t=0$ including the origin.
We justify this before estimating the profiles.

Subtract from $q$ a smooth radial function equal to $4/r^2$ for
$r\ge1/8$ and zero near the center, multiplied by $\chi$. This part
and its derivatives stay bounded through the terminal time. For late
enough switch-on the remainder is supported on $r<1/4$ and has finite
absolute space-time integral. The shell contributes at most
$C\int^\infty\exp(-m\tau)R^{m+1}\dd\tau$. For the stationary tail we need
\[
 \int^\infty\exp(-\tau)\int_{2\exp(-\tau/2)\sqrt{R-1}}^{1/4}
                       r^{n-3}\dd r\dd\tau<\infty .
\]
The integrand in $\tau$ is $O(\exp(-\tau/2)/\sqrt R)$ for $n=1$,
$O((1+\tau)\exp(-\tau))$ for $n=2$ and $O(\exp(-\tau))$ for $n>2$.

At positive spatial separation all derivatives of the Gaussian are
bounded down to zero lag. Thus the free potential gives smooth normal
derivative data at the unit sphere up to time zero. Solve the caloric
Neumann problem with the opposite normal derivative and zero past.
The smooth switch gives compatibility at the initial time. Splitting
the history sufficiently late and using the same separation argument
shows that both potentials are bounded and smooth through $t=0$ outside
any fixed neighborhood of the origin, uniformly also as $r\to\infty$
in the whole space.

Near the origin a smooth radial function is smooth in $r^2$, by evenness
on each line through zero. This applies also in dimension one. With
$e_d=E_d(t=0,r=0)$ we obtain
\begin{equation}\label{correction}
 \begin{split}
 E_d&=e_d+O(\exp(-\tau)+\exp(-\rho)),\qquad E_{d,x}=O(\exp(-\tau)),\\
 \partial_\tau^j E_d&=O_j(\exp(-\tau)+\exp(-\rho))\quad(j\ge1),\\
 (\partial_\tau+x\partial_x)E_d&=O(\exp(-\tau)).
 \end{split}
\end{equation}

\subsection{Uniform profile estimates}

Put $w_d=\partial_\tau U_d$ and $h_d=\partial_\tau^2U_d$. We first
estimate the potentials for polynomially large $x$. To approach the
terminal time at a fixed positive radius, we must also control $x$
exponentially large in $\tau$.

\begin{lemma}\label{profiles}
For fixed $P>0$, uniformly on $0\le x\le\tau^P$ as $\tau\to\infty$,
\begin{equation}\label{near}
 U_d=G_d(\tau)+O_P(1),\qquad
 w_d=g_d(\tau)+O_P(L^2/\tau),\qquad h_d=o(1).
\end{equation}
Also $w_d\sim g_d$ on $0\le x\le R/2$. In the exterior $x\ge R+1$
the same estimates \eqref{near} hold with $\rho$ in place of $\tau$
and $\log\rho$ in place of $L$ on the right, uniformly as $\rho\to\infty$.

In particular $U_1$ stays bounded. In the interior $x\le R+1$,
$w_a/g_a(\tau)\to1$ and $w_1/g_a(\tau)\to0$ as $\tau\to\infty$.
In the exterior the two limits use $g_a(\rho)$ and $\rho\to\infty$.
Consequently any fixed tolerance in these comparisons holds throughout
$\tau\ge\tau_*$, $\rho\ge\rho_*$ for sufficiently large thresholds.
At a fixed positive radius in this set we use these inequalities up to
the terminal time.
\end{lemma}

\begin{proof}
First work on $\R^n$. The semigroup $P_h^d$ of \eqref{OU} without the
forcing sends $x=|y|^2/2$ to the law of
\[
        \tfrac12\left|\exp(-h/2)y+\sqrt{d(1-\exp(-h))}\,Z\right|^2
\]
with $Z$ a standard $n$-dimensional Gaussian. For $h\ge1$ the distance
in total variation from $\pi_d$ is at most
$C(1+\sqrt x)\exp(-h/2)$. This follows by varying the mean and variance
in the Gaussian density and then taking the squared norm. We have
\begin{equation}\label{rep}
 \widetilde U_d(\tau,x)=\int_0^\infty P_h^d Q(\tau-h,\cdot)(x)\dd h .
\end{equation}
The switch makes this a finite integral locally in $\tau$. We may take
any fixed number of $\tau$ derivatives under the integral. The profile
gives $\norm{\partial_\tau^j Q}_\infty\le C_j R\tau^{-j}$ after the
switch. In particular $|\partial_\tau^j\widetilde U_d|\le C_j(1+\tau)^2$
for all $x$ and $j\ge0$ at late times.

\emph{The centered integral.}
Subtract $G_d$ in \eqref{rep}. When estimating derivatives we
differentiate before splitting the integral. For $x\le\tau^P$ the
portion $h\ge C_P L$
of the centered integral, including any fixed number of derivatives,
is smaller than any prescribed inverse power of $\tau$ by taking $C_P$
large. On $0\le h\le C_PL$ the first two derivatives of the centered
integral cost $O_P(L^2/\tau)$ and $O_P(L^2/\tau^2)$ respectively.
For $x\le R/2$ the first bound improves to
$C_P L^2\exp(-cR)/\tau$ plus the arbitrarily small tail. Indeed the
displayed Gaussian and the invariant law each give probability at most
$C\exp(-cR)$ to $x'>3R/4$, since the gap in radial distance is at least
$c\sqrt R$. For smaller $x'$ the exponential in \eqref{shape} gives the
same improvement on $\partial_\tau Q(\tau-h,x')$, since
$R(\tau-h)=R+o(1)$ there. This is $o(g_d)$ even for
$g_1\gtrsim 1/(\tau L^{3/2})$.

To estimate the undifferentiated integral, freeze $\tau-h$ at $\tau$
in both terms on $h\le C_PL$. Integrating the first derivative bound
times $h$ costs $O_P(L^3/\tau)$. Extending the frozen integral to infinity
by the same Gaussian comparison yields, uniformly on $x\le\tau^P$,
\begin{equation}\label{frozenapprox}
 \widetilde U_d(\tau,x)=G_d(\tau)+B_d^*(x)
                        +O_P(L^3/\tau)+O_P(\tau^{-2}),
\end{equation}
where the profile at $R=R(\tau)$ is
\[
 B_d^*(x)=\int_0^\infty\big(P_h^d\Phi_R(x)-g_d\big)\dd h,\qquad
                        \LL_d B_d^*=g_d-\Phi_R .
\]
The Gaussian comparison gives convergence and zero invariant mean.
Integrating the semigroup equation in $h$ gives the differential identity.
For fixed $R$, the smooth radial function $\Phi_R(|y|^2/2)$ has bounded
derivatives, and each spatial derivative of its Gaussian average gains a
factor $\exp(-h/2)$. Thus $B_d^*$ is smooth at $x=0$ and its flux there
vanishes, since $x\pi_d(x)=O(x^m)$.

\emph{The frozen profile.}
For a function $l$ and $x>0$ define
\[
 T_d l(x)=\frac1{d x}\int_0^\infty \exp(-z/d)(1+z/x)^{m-1}l(x+z)\dd z,
 \qquad \mathcal S_d=xT_d .
\]
Integration of the flux from either end gives
\begin{equation}\label{fluxfrozen}
 (B_d^*)'(x)=\frac{\int_0^x(g_d-\Phi_R(y))\pi_d(y)\dd y}{d x\pi_d(x)}
                 =T_d(\Phi_R-g_d)(x).
\end{equation}
Up to $R+1$ the absolute derivative is bounded by
$C g_d\Pi_d(x)/(d x\pi_d(x))$. For $x\ge1$ use the total invariant mass
and $\Pi_d(x)\ge\Pi_d(1)$, and for $x<1$ use the inner constant.
Beyond $R+1$ the second expression gives $C(g_d/x+1/x^2)$.
By zero mean,
\[
 B_d^*(0)=-\int_0^\infty(1-\Pi_d)(B_d^*)'\dd x,\qquad
 |B_d^*(0)|\le Cg_d(1+\log R).
\]
Indeed $(1-\Pi_d)/\pi_d=O(1)$ for $x\ge1$ and $\Pi_d/(x\pi_d)$ stays
bounded at zero. Integrating the derivative to $R+1$ costs $O(1)$ since
$g_d\exp(R/d)R^{-m}=O(1)$. The exterior cost up to $\tau^P$ is
$O_P(g_dL+1/R)$. This proves \eqref{near} for the free potential.

\emph{Fixed physical radius.}
Take $\tau\ge\tau_b+1$, so that the switch is complete and
$Q=1/x$ for $x\ge R+1$. Set $V_j=\partial_\tau^j\widetilde U_d$.
Integrating the flux of \eqref{OU} from infinity gives
\begin{equation}\label{fluxouter}
        \partial_xV_j=T_d\big(\indicator_{\{j=0\}}Q-V_{j+1}\big).
\end{equation}
The derivative of the flux is integrable by the crude bounds above.
A nonzero limiting flux would force $V_j$ to be unbounded at fixed
$\tau$. All positive time derivatives of $Q$ vanish in the exterior.
For $j=0,1,2$ it follows that
\begin{equation}\label{transp}
       |(\partial_\tau+x\partial_x)V_j|\le C(1+\tau)^2/x .
\end{equation}
Indeed $\mathcal S_d1=1+O(1/x)$, $\mathcal S_d Q=O(1/x)$ there, and
\eqref{fluxouter} bounds $|\partial_x V_{j+1}|$ by $C(1+\tau)^2/x$,
using derivatives through $V_4$. Integrate the difference
$V_{j+1}(x+z)-V_{j+1}(x)$ against the exponentially decreasing weight.

At fixed large $\rho$ put $s_0=\rho+15\log\rho$. If $\tau\ge s_0$,
follow $x(s)=\exp(s-\rho)$ from $s_0$ to $\tau$. This path starts at
$\rho^{15}$ and stays above $R(s)+1$ by \eqref{radiusreg}. The total
error in \eqref{transp} is bounded by
\[
 C\int_{s_0}^\infty(1+s)^2\exp(\rho-s)\dd s=O(\rho^{-13}).
\]
At the starting point, or directly when $\tau\le s_0$ and $x\ge R+1$,
use \eqref{near} with $P=15$. Over $0\le\tau-\rho\le15\log\rho$ the
change in $g_d$ is $O(g_d(\rho)\log\rho/\rho)$ by Lemma~\ref{masses}.
The change in $G_d$ is $O(g_d(\rho)\log\rho)=o(1)$.
This proves the exterior estimates. Equation~\eqref{correction}
preserves all bounds on the ball. The comparisons for $w_a,w_1$
follow from \eqref{scales} and the lower bound on $\ell$.
\end{proof}

\section{Reconstruction of a monotone autonomous law}\label{reconstruct}

The prescribed source must take the same value whenever the two
concentrations agree. Pierre and Schmitt recover reactions algebraically
from explicit profiles in \cite[proof of Lemma~3.2, equations (31) to (35)]{PS23}.
Here we use the geometry of the two heat potentials. We show that on
each high product level the reactant decreases strictly from the center
to a limiting radius at time zero. We then extend the recovered rate
past both ends of this interval while preserving monotonicity.

Write $u=U_1$ and $v_*=U_a$. The chemical coordinates will be $C_*-u$
and a vertical translate of $v_*$, after a correction to the source.
Define
\[
 \begin{split}
 J&=u_x w_a-v_{*,x}w_1,\qquad
 N_d=q_\tau U_{d,x}-q_x w_d,\\
 D_d&=w_d+xU_{d,x}=\exp(-\tau)\,\partial_t U_d\big|_r .
 \end{split}
\]
Here $q$ is the physical rate \eqref{forcing} expressed in similarity
coordinates. The determinant of the map from $(\tau,x)$ to
$(C_*-u,v_*)$ is $J$. Where this map is invertible, the derivatives
of $q$ with respect to the two new coordinates are $N_a/J$ and $N_1/J$,
respectively.

\subsection{Orientation of the state map}

\begin{lemma}\label{orientation}
For $\tau$ and $\rho$ sufficiently large, including $x=0$ by limits,
\begin{equation}\label{signs}
                  w_a>0,\qquad J>0,\qquad N_1>0,\qquad N_a>0 .
\end{equation}
In the outer region $x\ge R+1$ one has uniformly as $\rho\to\infty$,
\begin{equation}\label{outerD}
                      D_d=\frac{1+o(1)}x .
\end{equation}
\end{lemma}

\begin{proof}
Lemma~\ref{profiles} gives $w_a>0$. We check the other signs on four
regions. Near zero we integrate the flux from the center. Near the outer
edge of the shell the stationary tail gives a lower bound by integrating
from infinity.

\emph{Center, $0\le x\le R/2$.}
The exact inner flux identity, valid also on the ball, is
\begin{equation}\label{fromzero}
 U_{d,x}=\frac{\int_0^x(w_d(y)-Q(y))\pi_d(y)\dd y}{d x\pi_d(x)} .
\end{equation}
The source $Q=R\exp(-\kappa R/2)$ is $o(g_1)$. By Lemma~\ref{profiles},
$U_{d,x}=(1+o(1)) g_d L_d(x)$, where
\[
 L_d(x)=\frac{\Pi_d(x)}{d x\pi_d(x)}
       =\frac1d\int_0^1 s^{m-1}\exp((1-s)x/d)\dd s .
\]
Thus $L_1\ge aL_a$ with $a>1$. It follows that
$J\ge(\beta+o(1))g_1g_a L_1>0$. Here $q_x=0$ and
$q_\tau/q=1+O(1/\tau)>0$, giving $N_d>0$.

\emph{Inner side, $R/2\le x\le R-D$.}
Fix a large $D>2$ before taking $\tau$ large. The integral of $w_d\pi_d$
up to $x$ is $(1+o(1))g_d$. Indeed this holds up to $R/2$ by the central
estimate. The remaining invariant tail decreases exponentially in $R$,
whereas $|w_d|/g_d$ grows at most as a power of $L$ on this interval.
The substitution in Lemma~\ref{masses} gives
\[
             \int_0^x Q\pi_d\le g_d\big(C\exp(-(\kappa-1/d)D)+o(1)\big).
\]
Choose $D$ so that this is at most $g_d/2$ for both $d$ at late times.
Then $U_{d,x}\asym g_d\exp(x/d)x^{-m}>0$. In particular
$|w_d|/U_{d,x}=o(1)$ and
\[
             \frac{|w_1| v_{*,x}}{w_a u_x}
                       \le C L^C\exp(-\beta x)=o(1).
\]
The inner exponential and the bounded derivative of $\psi$ give
$|q_x|/q=O(1)$ and $q_\tau/q=1+O(1/\tau)$. These prove the signs.

\emph{Main shell, $R-D\le x\le R+1$.}
Here $\Phi_R\ge c_D/R$. The bump is positive on the compact interval
$[-D,0]$ in the shifted variable, and the term $1/x$ is fully present
from zero onwards in that variable. Both first derivatives of $\Phi_R$
in $R$ and $x$ are bounded by $C_D R$. It follows that
\[
          q_\tau/q=1+O_D(R^2/\tau),\qquad |q_x|/q=O_D(R^2).
\]
Use the outward flux
$\partial_x\widetilde U_d=T_d(Q-\partial_\tau\widetilde U_d)$,
obtained as in \eqref{fluxouter} for $j=0$ without restricting $x$.
The portion $x+z\in[R+1,R+2]$ of $T_d Q$ alone gives $c_D/R^2$.
The full term is bounded by $C_D$. For the term involving
$\partial_\tau\widetilde U_d$ use \eqref{near} on $z\le\tau^2$ and
the crude polynomial bound beyond it. This costs
$O_D((g_a+L^2/\tau)/R)$, smaller than every inverse power of $R$.
By \eqref{correction} the derivative of the smooth correction in $x$
is $O(\exp(-\tau))$. Thus
\[
                       c_D R^{-2}\le U_{d,x}\le C_D .
\]
Both $|w_d|$ and $|w_1|/w_a$ are smaller than every inverse power of
$R$. This proves \eqref{signs} even at the flat edge of the bump.

\emph{Exterior, $x\ge R+1$.}
First use free potentials and suppress tildes. Equation~\eqref{fluxouter}
implies
\[
          D_d=\mathcal S_d Q+w_d-\mathcal S_d w_d,\qquad
                 \partial_x w_d=-T_d h_d .
\]
The first term is $x^{-1}(1+O(1/x))$. We have
$\mathcal S_d1=1+O(1/x)$ and $|w_d|=o(1)$ as $\rho\to\infty$.
For $0\le z\le2\tau^2$ the parameter $\tau-\log(x+z)$ is at least
$\min(\rho,\tau-2\log\tau)-\log 3$. Thus $h_d=o(1)$ uniformly there
by Lemma~\ref{profiles}. In the derivative formula, split the integral
at $\tau^2$ to obtain $|\partial_x w_d(x+z)|\le o(1)/x$ for
$0\le z\le\tau^2$. The remaining exponential tails are negligible by
the crude polynomial bounds, even relative to $1/x$ since $x\le\exp(\tau)$.
Integrating the increments, bounded by $o(1)z/x$ on this interval,
gives $w_d-\mathcal S_d w_d=o(1)/x$.

On the ball the correction to $D_d$ is $O(\exp(-\rho)/x)$ by
\eqref{correction}. This proves \eqref{outerD}. Finally,
\[
            J=\frac{D_1w_a-D_a w_1}{x}>0,\qquad
            N_d=\frac{q D_d}{x}>0
\]
since $w_1/w_a\to0$ as $\rho\to\infty$ and $q=\exp(\tau)/x$ here.
\end{proof}

\subsection{Preparing a constant exterior rate}

Where the product is low, a single pair of concentrations might occur at
several points. We eliminate the need for an inverse there by making the
source constant. The change occurs only in a short final interval, so it
has little effect on the potentials. Its effect on their time derivatives
requires a separate estimate.

First choose thresholds so that the strict comparisons above hold with
room on
\[
            \mathcal D=\{\tau\ge\tau_*,\ \rho\ge\rho_*\},
\]
with $\tau_*>\tau_b+1$ and physical radius below $1/2$. In particular
take $|xD_d-1|\le1/8$, $w_a\ge(7/8)g_a(\rho)$ and
$|w_1|\le g_a(\rho)/16$ in its exterior $x\ge R+1$.
Fix $V_*$ larger by at least two than an upper bound for $U_a$ on the
complement and on both faces of $\mathcal D$. Such a bound exists by
regularity before the terminal time and boundedness away from the origin.

For a large fixed $\delta$, take a smooth nondecreasing function
$H_\delta(s)\ge\max(\delta,s)$ equal to $\delta$ for $s\le\delta/2$
and to $s$ for $s\ge2\delta$. One may convolve $\max(\delta,s)$ with
an even smooth probability density supported in $[-\delta/4,\delta/4]$.
Set
\[
        A(r)=H_\delta(4/r^2)-4/r^2,\qquad A(0)=0.
\]
This is a smooth bounded nonnegative radial function vanishing near the
origin. Take $\delta$ so large that wherever $4/r^2>\delta/2$, the
preliminary $U_a$ exceeds $V_*+3$ for all sufficiently late times.
Indeed in the exterior $\rho>\log(\delta/2)$, and in the interior we
can take $\tau$ large. Apply Lemmas~\ref{masses} and \ref{profiles}.

Add $\omega(t)A(r)$ to the physical source, where $0\le\omega\le1$ is
smooth and nondecreasing, zero before $-h$ and one from $-h/2$ onwards.
Choose $h>0$ small after fixing $\delta$. Let $Z_d$ denote the extra
heat potential and set $U_d^+=U_d+Z_d$. Use superscripts $+$ on
$w_d,D_d,J,N_d$ for the corrected potentials, retaining the
\emph{preliminary} $q$ in $N_d^+$. For $-h\le t\le0$ we have
\begin{equation}\label{z}
 \begin{split}
 0&\le Z_d\le h\norm{A}_\infty,\qquad \partial_t Z_d\ge0,\\
 \partial_t Z_d&=\int_{-h}^t S_d(t-s)A\,\omega'(s)\dd s
                =\omega(t)A+o_h(1).
 \end{split}
\end{equation}
Here $S_d$ is the physical heat semigroup. The derivative formula follows
by changing to the age variable. The uniform error is at most
$\sup_{0\le s\le h}\norm{S_d(s)A-A}_\infty$, which tends to zero by
strong continuity on continuous functions on the closed ball, or on
bounded uniformly continuous functions on $\R^n$.

For $r\le1/2$ we have $|\partial_r Z_d|\le C_\delta h r$ by radiality
and a uniform bound on the second derivatives of $S_d(s)A$ for
$0\le s\le h$. For the latter bound, localize $A$ smoothly near the
closed interior ball. The remaining data have positive separation,
so their contribution is exponentially small by the Gaussian bound
and has bounded derivatives by interior heat estimates. This requires
no compatibility of $A$ at the sphere.

For $x\le R+1$ the perturbations of $w_d$ and $U_{d,x}$ are
$O_\delta((1+R)\exp(-\tau))$ when switched on, by \eqref{coords}
and \eqref{z}. The preceding lower bounds for $w_a,J,N_d/q$ in
these regions decay at most polynomially in $\tau$, and the coefficients
multiplying the errors grow at most polynomially. Since $\tau\ge-\log h$
during the switch, all signs persist for sufficiently small $h$.

On $\mathcal D\cap\{x\ge R+1\}$ the change in $w_d$ is bounded by
\[
 C_\delta(\exp(-\tau)+h\exp(-\rho))=o_h(1)g_a(\rho)
\]
uniformly for $-h\le t<0$. Indeed $\rho_*\le\rho\le\tau$,
$\tau\ge-\log h$, and $g_a(\rho)$ has a polynomial lower bound.
In contrast, the common addition to $xD_d$ need not be small. Write
$B_0=\exp(-\rho)\omega(t)A(r)\ge0$. Since $x\exp(-\tau)=\exp(-\rho)$,
\eqref{z} gives
\[
 xD_d^+=xD_d+B_0+\exp(-\rho)o_h(1).
\]
Before the switch both extra terms vanish. Our thresholds and a sufficiently
small $h$ give, on $\mathcal D\cap\{x\ge R+1\}$,
\[
 \tfrac34+B_0\le xD_d^+\le\tfrac54+B_0,\qquad
 w_a^+\ge\tfrac34g_a(\rho),\qquad |w_1^+|\le\tfrac18g_a(\rho).
\]
It follows that
\begin{equation}\label{jeta}
 \frac{x^2 J^+}{g_a(\rho)}
 \ge \tfrac34(\tfrac34+B_0)-\tfrac18(\tfrac54+B_0)
 =\tfrac{13}{32}+\tfrac58B_0 .
\end{equation}
Also $N_d^+=qD_d^+/x>0$. Fix $h$ small enough that $Z_d\le1$ as well.

For $x\le R+1$ the preliminary source satisfies
\[
 q\gtrsim \exp(\tau)\min\{R\exp(-\kappa R/2),1/R\}\longrightarrow\infty
\]
uniformly. There $A$ vanishes for late times, and eventually $q>2\delta$.
Outside this region $q=4/r^2$. Hence on an entire terminal interval
\begin{equation}\label{actual}
            q+\omega A=H_\delta(q),\qquad
      H_\delta(q)>\delta\ \Longrightarrow\ U_a^+>V_*+2 .
\end{equation}
Indeed, for the implication in the exterior one must have $4/r^2>\delta/2$.

\subsection{The high-level inverse and both its edges}

Choose $C_*>2+\sup U_1^+$ and put $c=C_*-U_1^+$, $s=U_a^+$.
Every point with $s>V_*$ lies in $\mathcal D$, since $Z_a\le1$.
For each fixed $x\ge0$, admissible times in $\mathcal D$ form a
half-line. At its left endpoint $s<V_*$. By Lemma~\ref{profiles},
$s\to\infty$ as $\tau\to\infty$, and $w_a^+>0$ throughout.
Thus every level $s>V_*$ is a single smooth graph
$\tau=\tau(s,x)$ for $0\le x<\infty$. Along it
\[
       \left.\frac{\partial c}{\partial x}\right|_s=-J^+/w_a^+<0.
\]
Its image in the reactant coordinate is an interval
$b_-(s)<c\le b_+(s)$. Define $\mathcal Q(c,s)=q(\tau,x)$ on this
strip by inversion. Both partial derivatives are strictly positive
by the corrected determinant and numerator signs.

At the upper edge $x=0$, even radial smoothness gives smooth dependence
on $(\tau,x)$ up to the boundary, also when $n=1$. The Jacobian is
nonzero there. Along this graph the rate has derivative
$q_\tau/w_a^+>0$ in $s$.

For the other edge let $x\to\infty$ on graphs with levels in a fixed
compact subinterval of $(V_*,\infty)$. Then
$\tau\ge\rho_*+\log x\to\infty$. No subsequence can satisfy
$x\le R+1$ since $G_a(\tau)\to\infty$.
In the exterior a subsequence with $\rho\to\infty$ would give
$G_a(\rho)\to\infty$. Thus the possible limiting radii stay in a compact
interval away from zero. The outer face is excluded by the level bound
there and continuity through $t=0$.

At each fixed $0<r\le2\exp(-\rho_*/2)$ the terminal fast potential
has strictly negative radial derivative. Indeed
\[
        \partial_r U_a^+=\frac2r(D_a^+-w_a^+),
\]
where $D_a^+\to0$ by physical smoothness at positive radius, whereas
$w_a^+\ge(3/4)g_a(\rho)>0$. Every converging sequence of levels therefore
has a unique limiting radius at its limiting level. The implicit function
theorem gives a smooth function $r_e(s)$ and hence a smooth
$b_-(s)=C_*-U_1^+(0,r_e(s))$ in physical coordinates. The edge rate
$4/r_e(s)^2$ has strictly positive derivative in $s$.

To invert at this edge use physical variables. By \eqref{jeta},
\[
 U_{1,r}^+ U_{a,t}^+-U_{a,r}^+ U_{1,t}^+
       =\frac{2x\exp(\tau)}r J^+\ \ge\ c_1\frac{g_a(\rho)}{r^3}.
\]
This bound passes to $t=0$ at each such radius. The corresponding
numerators are $-q_r U_{d,t}^+>0$, since $q_t=0$, $q_r=-8/r^3$ and
$U_{d,t}^+\gtrsim 1/r^2$ by the lower bound on $xD_d^+$.
Locally extend the smooth physical functions across $t=0$
\cite{Seeley} and apply the ordinary inverse function theorem.
Restricting back to $t\le0$ gives a smooth inverse up to the lower edge,
with strictly positive partial derivatives of $\mathcal Q$ there.
The local extensions need not solve a heat equation beyond time zero.

\subsection{Extension and return to the autonomous equation}

At each edge $c=b(s)$, flatten the graph and extend $\mathcal Q$
smoothly to a collar past it by local half-space extension \cite{Seeley}
and a partition of unity. Both partial derivatives and the derivative
along the edge are positive, so we can take the collar to satisfy
\begin{equation}\label{collar}
 \begin{split}
 &\mathcal Q_c>0,\qquad\mathcal Q_s>0,\qquad\mathcal Q_s+b'\mathcal Q_c>0,\\
 &\tfrac12\mathcal Q(b(s),s)<\mathcal Q(c,s)<2\mathcal Q(b(s),s).
 \end{split}
\end{equation}
The width may depend on $s$. We now compress the whole exterior
into this collar without losing either sign.

Let $P$ be smooth and bounded on $[0,\infty)$, equal to the identity
near zero, with $0<P'\le1$ and $P-zP'$ bounded. For instance integrate
$\exp(-z\eta_0(z))$ from zero, where $\eta_0$ is smooth, nonnegative,
zero near zero and one from one onwards. Put $j=1$ at the upper and
$j=-1$ at the lower edge. For $j(c-b)\ge0$ use
\[
        c'=b(s)+j\eta(s)P(z),\qquad z=j(c-b(s))/\eta(s),
\]
where $\eta$ is smooth and positive. Then $\partial_c c'=P'>0$.
The $s$ derivative of $\mathcal Q(c',s)$ is
\[
 P'\mathcal Q_s+(1-P')(\mathcal Q_s+b'\mathcal Q_c)
                  +j\eta'(P-zP')\mathcal Q_c
\]
at $(c',s)$. The first two terms form a convex combination of strictly
positive quantities.

On a compact level interval choose a closed collar of width $d_0>0$
satisfying \eqref{collar}. Let $\mu>0$ bound $\mathcal Q_s$ and
$\mathcal Q_s+b'\mathcal Q_c$ from below there, and let $K$ bound
$\mathcal Q_c$ from above. It suffices that
\[
 \eta\norm{P}_\infty<d_0,\qquad
 |\eta'|K(1+\norm{P-zP'}_\infty)<\mu/2 .
\]
On each such interval choose a single positive constant small enough
for both bounds. Average these constants with a locally finite partition
of unity subordinate to the interiors of the intervals. The result
$b_0(s)>0$ is an admissible common bound for $\eta$ and $|\eta'|$,
since it is at most the largest active constant at $s$.
On $(V_*,\infty)$ take a locally finite smooth partition of unity
$\{\varphi_i\}_{i\ge1}$ with compact supports in that open interval.
In $\eta=\sum_i\epsilon_i\varphi_i$, choose each $\epsilon_i$
positive and less than
\[
 2^{-i}\frac{\min_{\operatorname{supp}\varphi_i} b_0}
 {1+\norm{\varphi_i}_\infty+\norm{\varphi_i'}_\infty}.
\]
Then both pointwise bounds hold. Since $P$ is the identity near zero
the composition agrees exactly with the given function near each edge.
The resulting smooth extension $\overline{\mathcal Q}$ has both derivatives
positive for every finite $c$ and satisfies
\begin{equation}\label{edges}
 \tfrac12\mathcal Q(b_-(s),s)\le\overline{\mathcal Q}(c,s)
                  \le2\mathcal Q(b_+(s),s).
\end{equation}

Let $\zeta_1$ be smooth and nondecreasing, zero below $V_*+1$ and one
above $V_*+2$. Define, with the second term zero below the cutoff,
\[
           P_0(c,s)=\delta+\zeta_1(s)
                           [H_\delta(\overline{\mathcal Q}(c,s))-\delta].
\]
This function is nondecreasing in both arguments and at least $\delta$.
Since $r_e(s)\to0$ as $s\to\infty$ by boundedness away from the origin,
\eqref{edges} gives strictly positive derivatives for every finite $c$
at all sufficiently large $s$.

At the center $s=G_a(\tau)+O(1)$ and
$\log(1+\mathcal Q(b_+(s),s))\le\tau+O(\log R+1)$.
For $2^k\le\tau<2^{k+1}$, \eqref{dominate} gives $s>H(2^{k+4})$
for all sufficiently large $k$, since $b_k\to\infty$. The strict
inequality ensures $B(s)\ge2^{k+4}$ even if $F$ jumps, whereas
\eqref{edges} gives $\log(1+\sup_c P_0(c,s))\le2^{k+2}$.
Thus $\sup_c P_0(c,s)\le F(s)$ at large $s$. On the remaining half-line
this supremum is bounded by \eqref{edges} and the cutoff.

Choose $v_b>1$ so large that $F(v_b-1)$ dominates this latter bound.
Take a smooth nondecreasing cutoff $\zeta_0$ zero for $v\le v_b-1$
and one for $v\ge v_b$. Take $h_0(c)$ smooth and nondecreasing,
positive on $c>0$, equal to $c/2$ near zero and one for $c\ge2$,
with $\tfrac12\min(1,c)\le h_0(c)\le\min(1,c)$. Blending $c/2$
into one by a smooth
nondecreasing cutoff on $[1,2]$ suffices. Define the autonomous law
\begin{equation}\label{finalrate}
                 f(c,v)=h_0(c)\zeta_0(v)P_0(c,v-v_b).
\end{equation}
Monotonicity of $F$ gives \eqref{sharp}. The derivative assertions of
Theorem~\ref{main} follow from those for $P_0$, and $h_0(c)/c$ has
a positive lower bound on each bounded positive strip.

Along the path $c=C_*-U_1^+$, $v=v_b+U_a^+$ the two outer factors are one.
On the terminal interval from \eqref{actual}, any source value above
$\delta$ has $s>V_*+2$, where the inverse recovers $q$ and
$P_0=H_\delta(q)$. At source value $\delta$ the same identity holds if
$\zeta_1(s)>0$, since then $s>V_*$ and the inverse is defined.
If $\zeta_1(s)=0$ the law gives $\delta$ directly.

Thus \eqref{system} holds exactly on this interval. Restart at any
interior time. The data are smooth and bounded, with zero normal
derivatives on the ball. The reactant stays above two and the product
diverges at the center as $t\uparrow0$ by \eqref{dominate}. This proves
the converse of Theorem~\ref{main}.

\section{How close is the example to a fixed rate?}\label{calibrate}

For a regular critical envelope we can choose the motion of the shell
so that the fast mean follows a prescribed function exactly. This gives
a lower bound on the rate with a fixed shift in the product concentration.
We then compare two rates at the \emph{same} product concentration to
measure how much dependence on the reactant remains.

\begin{proposition}\label{cal}
Suppose $F(v)=\exp S(v)$ for all sufficiently large $v$, where
\[
 S(v)=z v^\gamma(\log v)^{-p}(\log\log v)^{-\nu},\qquad z>0.
\]
Assume either $p<m-1/(a-1)$, or $p=m-1/(a-1)$ and $\nu<-1/(a-1)$.
In each setting of the converse in Theorem~\ref{main}, the example
may be chosen so that for some $C>0$, all $c>0$ and all sufficiently
large $v$,
\begin{equation}\label{squeeze}
      \exp S(v-C)\le\frac{f(c,v)}{\min(1,c)}\le \exp S(v).
\end{equation}
\end{proposition}

\begin{proof}
Let $W$ be the inverse of $S$ near infinity. To make
$G_a(\tau)-W(\tau)$ constant after the switch, replace \eqref{radius}
by the implicit equation
\begin{equation}\label{calibrateeq}
       K_a(R(\tau))=W'(\tau),\qquad
          K_d(R)=\int_0^\infty \Phi_R(x)\pi_d(x)\dd x .
\end{equation}
As in Lemma~\ref{masses},
\[
 K_d=C_d R^m\exp(-R/d)(1+O(1/R)),\qquad
 K_d'/K_d\to-1/d,\qquad |K_d^{(j)}|\le C_j K_d .
\]
For the derivative limit split at $R/2+1$ and substitute $x=R+y$
above it. The moving endpoint terms are exponentially small relative
to the main mass. After extracting $R^m\exp(-R/d)$, differentiation of
$(1+y/R)^{m-1}$ costs $O(R^{-2})$ after integration, since the remaining
weight has finite exponential moments near zero. The outer term after
extraction is $O(R^{-2})$ with derivative $O(R^{-3})$. Thus $K_a$
is eventually strictly decreasing to zero.

With $L=\log\tau$ and $Y(L)=\log W(\exp L)$ we have
\[
   L=\log z+\gamma Y-p\log Y-\nu\log\log Y .
\]
Implicit differentiation gives $Y\sim\beta L$, $Y'=\beta+O(1/L)$
and $Y^{(j)}=O_j(L^{-j})$ for $j\ge2$. Hence
\[
 W'(\tau)\asym\tau^{-1/a}L^{p\beta}(\log L)^{\nu\beta},\qquad
 \tau W''/W'\to-1/a,\qquad W^{(j+1)}=O_j(W'\tau^{-j}).
\]
In particular $W'$ is eventually positive and tends to zero, so
\eqref{calibrateeq} determines a unique large $R$. Taking logarithms
and then differentiating the implicit equation gives
\begin{align*}
 R&=L+[am-(a-1)p]\log L-(a-1)\nu\log\log L+O(1),\\
 \tau R'&\to1,\qquad R^{(j)}=O_j(\tau^{-j})\quad(j\ge1).
\end{align*}
After the switch the slow mean satisfies
\[
              g_1\asym\frac{L^{(a-1)(p-m)}(\log L)^{(a-1)\nu}}{\tau}.
\]
It is integrable precisely under the stated alternatives. In
Lemma~\ref{profiles} and the orientation estimates we may now use
$g_1\gtrsim 1/(\tau L^{C})$ for some finite $C$. The discarded errors
still have an extra inverse power of $\tau$ or an exponential in $R$.
Also $g_a=W'$ dominates $\tau^{-1}L^N$ for every fixed $N$.
Thus the inverse construction through \eqref{edges} applies.

At the upper edge $s=W(\tau)+O(1)$ and
$\log q=\tau+\log R-\kappa R/2$. Consequently $W(\log q)=s+O(1)$,
since $R\sup_{|\sigma-\tau|\le C R}W'(\sigma)=o(1)$.
At the lower edge $s=W(\rho)+O(1)$ by the uniform exterior estimate
and $\log q=\rho$. Both edge rates tend to infinity. By \eqref{edges},
$H_\delta$ therefore acts as the identity on the extended rate at
all high levels. A bounded shift in either logarithm costs $o(1)$ in
$W$, since $W'\to0$. Using also $1/2\le h_0(c)/\min(1,c)\le1$, we obtain
a fixed $C_0$ such that
\[
 \left| W\left(\log\frac{h_0(c)P_0(c,s)}{\min(1,c)}\right)-s\right|
 \le C_0
\]
for all $c>0$ and all sufficiently large $s$.

Choose $v_b>C_0+1$ in \eqref{finalrate}. Increase it if necessary so
that $F(v_b-1)$ dominates the bounded lower range of $P_0$. With
$s=v-v_b$ the argument of $W$ in the last display is
$\log(f(c,v)/\min(1,c))$ at high levels. Inverting $W$ now proves
\eqref{squeeze} with $C=v_b+C_0$.
\end{proof}

\subsection{Separation of the two edge rates}

For this calibrated construction put
$A_\phi=\int_{-\infty}^1\phi(y)\dd y>0$. At the same level $s$ let
$\tau_c$ denote the time parameter at the center and
$\rho_e=-\log(r_e(s)^2/4)$ the terminal radius parameter. As $s\to\infty$,
\begin{equation}\label{edgegap}
 \begin{split}
 b_+(s)-b_-(s)&\longrightarrow A_\phi,\qquad
 W(\tau_c)-W(\rho_e)\longrightarrow A_\phi,\\
 \log\frac{\mathcal Q(b_+(s),s)}{\mathcal Q(b_-(s),s)}
                       &\sim\frac{A_\phi}{W'(\tau_c)}\longrightarrow\infty .
 \end{split}
\end{equation}

To see where the constant comes from, take $x=R+y$ for fixed $y\le1$.
By \eqref{fluxfrozen},
\[
           (B_d^*)'(R+y)\longrightarrow
           d^{-1}\int_0^\infty\exp(-z/d)\phi(y+z)\dd z .
\]
The inner derivative bound in Section~\ref{construct} gives integrated
absolute contribution $o(1)$ up to $R/2$. On $R/2\le x\le R+1$ it
gives the integrable shifted majorant $C\exp(y/d)$. The contribution from
$R+1$ to $\tau^{15}$ is $O(g_d L+1/R)=o(1)$. Since $B_d^*(0)=o(1)$,
dominated convergence and Tonelli's theorem give
\[
 B_d^*(\tau^{15})\longrightarrow
 \int_0^\infty d^{-1}\exp(-z/d)
                \int_{-\infty}^{1}\phi(y+z)\dd y\dd z=A_\phi .
\]
The same conclusion holds if the upper radius is $\rho^{15}$ and the
profile is frozen at time $s_0=\rho+15\log\rho$, since
$R(s_0)+1<\rho^{15}\le s_0^{15}$ for large $\rho$.

Fix the domain and both switches. In physical coordinates let
$K_d^0=E_d(0,0)+Z_d(0,0)$, using $E_d=0$ on $\R^n$. At the center
\eqref{frozenapprox} has error $o(1)$. At radius $2\exp(-\rho/2)$
use the same estimate at $s_0$, where $x(s_0)=\rho^{15}$.
Replacing $G_d(s_0)$ by $G_d(\rho)$ costs
$O(g_d(\rho)\log\rho)=o(1)$. Following this physical point all the way
to time zero costs $O(\rho^{-13})$ by \eqref{transp}. The smooth
corrections tend to the same constant on the two paths. Thus
\[
 \begin{aligned}
 U_d^+(\tau,x=0)&=G_d(\tau)+K_d^0+o(1),\\
 U_d^+(t=0,r=2\exp(-\rho/2))&=G_d(\rho)+K_d^0+A_\phi+o(1).
 \end{aligned}
\]
Since $G_1$ has a finite limit, subtracting the slow values gives the
first limit of \eqref{edgegap}. Equality of the fast values gives the
second, using $G_a-W=\mathrm{const}$ after the switch.

In particular $\tau_c>\rho_e$ eventually. If $\rho_e/\tau_c$ stayed
below $1-\epsilon$ along a subsequence for some $\epsilon>0$, then
$\tau W'(\tau)\to\infty$ would force
$W(\tau_c)-W(\rho_e)\to\infty$ along it. Thus $\rho_e/\tau_c\to1$.
Integrating $|W''/W'|=O(1/\tau)$ on this interval gives
$W'(\sigma)/W'(\tau_c)\to1$ uniformly there. It follows that
$\tau_c-\rho_e\sim A_\phi/W'(\tau_c)$. The central log rate differs
from $\tau_c$ by $O(R(\tau_c))$, while the terminal log rate is
exactly $\rho_e$. Since $R(\tau_c)W'(\tau_c)\to0$, this proves the
last assertion of \eqref{edgegap}.

Both reactant values belong to the fixed interval $[2,C_*]$. For high
$s$ the cutoffs in \eqref{finalrate} leave both edge rates unchanged.
The value at the terminal edge is understood by continuity from the
open strip. Their ratio therefore diverges at the common product concentration
$v_b+s$. The shift in \eqref{squeeze} allows this divergence. The
estimate alone cannot transfer blow-up to a prescribed separated rate,
since increasing the reaction strengthens consumption and production
simultaneously.

\section{What the criterion decides}\label{limits}

The integral in \eqref{test} answers a question about a class of
reactions. In the convergent case the zero rate and the example
from Section~\ref{reconstruct} meet the same cap and have different
outcomes. We give three more comparisons to specify the scope of
the result.

\subsection{Reversing the diffusivities}

When the product moves more slowly, a direct comparison of kernels
gives a bound with no growth restriction. This classical argument
is useful for locating the role of $a>1$. See Collet and Xin~\cite{CX}
for the whole space and Douaifia and Abdelmalek
\cite[Theorem~2.1(i)]{DA} for the convex case.

\begin{proposition}\label{favorable}
For $0<a\le1$ there is $K_a\ge1$ depending only on the diffusivity
ratio and the domain such that
\[
 v(t)+K_a c(t)
 \le S_a(t)v_0+K_a S_1(t)c_0
 \le K_a S_1(t)(v_0+c_0).
\]
In the whole space or on a convex Neumann domain one may take
$K_a=a^{-m}$.
\end{proposition}

\begin{proof}
It suffices to prove $p_{as}(x,y)\le K_a p_s(x,y)$ for all $s>0$.
In fact, Duhamel's formula then gives
$P_a q\le K_a P_1 q=K_a(S_1(t)c_0-c(t))$.
For $a=1$ the result is immediate. Suppose $a<1$.
In the whole space compare the two Gaussians. In a convex domain
Li and Yau's gradient estimate~\cite[Theorem~1.4]{LY} gives
$\partial_t\log u\ge-m/t$ for positive Neumann heat solutions.
Thus $t^m u(t,x)$ is nondecreasing. Apply this to
$u(t,x)=p_{t+\epsilon}(x,y)+\epsilon$ and let $\epsilon\downarrow0$.

For a general smooth bounded domain work on one connected component.
Its closure has a uniform interior ball condition and a lower bound
on the second fundamental form. The parabolic Harnack inequality
of Jiaping Wang~\cite[Theorem~3.1]{JW}, with the same regularization,
gives constants $P,Q\ge0$ and $A>0$ such that, for $0<s<t$,
\[
 p_s(z,y)\le
 p_t(w,y)(t/s)^P
 \exp\left(\frac{A\,d_\Om(z,w)^2}{t-s}+Q(t-s)\right).
\]
Here $d_\Om$ is the intrinsic distance. For $s\le1$ compare ages
$as,s$ at one point. For $s\ge1$, the Markov property gives
\[
 p_{as}(x,y)\le\sup_z p_a(z,y)
 \le K_a\inf_w p_1(w,y)\le K_a p_s(x,y).
\]
With $D$ the intrinsic diameter, both comparisons allow
$K_a=a^{-P}\exp(AD^2/(1-a)+Q(1-a))$.
\end{proof}

\subsection{Two claims of unrestricted boundedness}

The converse in Theorem~\ref{main} conflicts with statements in two
preprints. We specify the versions and the points of disagreement,
since the signs and the order of the two equations affect the
comparison.

In \cite[Theorem~2, equations (4), (8) and (9)]{K23}, take constant
initial data $u_0=v_0=1$, reactions $-u,u$ and $\mu=C=1$.
The spatially constant solution
\[
                 u=\exp(-t),\qquad v=2-\exp(-t)
\]
violates the stated bound $v\le1$ at every positive time.
In equation (17) there, the two positive parts $U,V$ have separate
sign factors. When $U=0<V$, the term with index zero keeps the
positive contribution from the second reaction and loses the
negative one from the first. The sign asserted after (18) need
not hold. This elementary example tests the numerical bound.
For the global existence assertion, the reactions $-f,f$ from
Theorem~\ref{main} satisfy (4) with $\mu=1$ and give finite-time
blow-up on the ball.

Lemma~4 of \cite{K24}, used in the proof of Theorem~5 there, infers
a zero of the reaction from repeated values at different points
in space and time. On $(0,\pi)$ take
\[
                    w(t,x)=2+t+\exp(-t)\cos x .
\]
This positive Neumann solution has $w_t-w_{xx}=1$, yet
$w(t,\arccos(-t\exp t))=2$ for $t=0.1,0.2,0.3$. The spatial point
changes, so the repetitions need not give an extremum in time.

For comparison with Theorem~10 of the same preprint, put the product
first and the reactant second. Omit the factor $\zeta_0$ in
\eqref{finalrate}. This leaves the constructed trajectory unchanged
since $v\ge v_b$, and $P_0$ is defined even below the cutoff.
For positive states the first reaction is strictly positive and the
second strictly negative. They sum to zero and point inward or vanish
at the axes. Thus (25), (26) and (27) there hold, yet the solution
from smooth positive data on the ball blows up in finite time.
These comparisons concern bounded classical solutions up to their
maximal time. They make no assertion about weak continuation.

\subsection{Prescribing the rate}

At $a=2$ in dimension $n\ge3$, Proposition~\ref{cal} permits the bounds
\[
 \min(1,c)\exp((v-C)^2)\le f(c,v)\le \min(1,c)\exp(v^2)
\]
at high $v$. The ratio of the two bounds grows as $\exp(2Cv-C^2)$.
In fact \eqref{edgegap} exhibits an unbounded variation of the rate
at a fixed product level as that level tends to infinity, even with
$c$ in a compact subinterval of $(0,\infty)$. A fixed power of $c$
cannot have this property.

The test therefore leaves a separate problem for
$c^\alpha\exp(v^2)$ in dimensions $n\ge3$. Even for $\alpha=1$,
the rate is fixed in advance, so we can no longer construct
the reaction from prescribed profiles. We address this case
in a separate manuscript.

Another question concerns the geometry of the vessel. Does every smooth bounded
reflecting domain admit an autonomous example whenever
$\calI(F)<\infty$?

\section*{Code and verification}\label{proof-checks}

The \href{https://github.com/Krymonota/reaction-diffusion-bounds}{companion
repository \texttt{Krymonota/reaction-diffusion-bounds}} contains the
\TeX{} source, arithmetic checks and Lean files.
\IfFileExists{./revision.tex}{The exact sources are at \href{https://github.com/Krymonota/reaction-diffusion-bounds/tree/d9e182ce47f9cb4c70a47cd0daf1bc7305428ac4}{commit \texttt{d9e182ce47f9}}.
\space}{}
The checks expand polynomial identities used in the energy estimate,
the change of variables, the extension of the rate and the
logarithmic exponents.

The Lean theorem \texttt{LogTest.test\_criterion} starts from
a measurable, eventually positive $B$ comparable to
$v^\gamma(\log v)^{-p}(\log\log v)^{-\nu}$. It determines when
\eqref{test} diverges, including equality in \eqref{p} and
\eqref{twolog}. For $F(v)=\exp(v^2)$ and $a=2$,
\texttt{LogTest.exponential\_cap} gives the transition at $n=2$
in Table~\ref{dimensions}. The link from the integral to boundedness
or blow-up is the analytic argument of Theorem~\ref{main}.

One step in that argument has a separate formal proof. In
Lemma~\ref{exclude}, a large source might be concentrated very
close to the observation point. The theorem
\texttt{LogTest.Cylinders.exclude} takes the energy and kernel
estimates as hypotheses. It proves that the mass of the high
sources decreases geometrically on the nested cylinders and
bounds their total contribution at the point. The heat equation
estimates that supply the hypotheses are proved in Section~2.

The paper, figures and \TeX{} source are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The code is licensed under the
\href{https://www.apache.org/licenses/LICENSE-2.0}{Apache License 2.0}.

\paragraph{Contributions and use of AI.}\leavevmode\phantomsection\label{ai-use}%
This question about transport and reaction grew out of a project
in marine science. I chose to pursue it and asked for a clear
distinction between a bound on a class of rates and a conclusion
about a particular rate. I also asked how the result compared with
earlier work and which steps could be checked in Lean.

OpenAI Codex, including GPT-6.3 Astra, developed the proofs and
examples, searched the literature, wrote the code and drafted the
paper. Separate Codex runs reviewed the arguments, references and
calculations.

My review of the paper and its revisions focused on the main
claims and the outline of the argument. I did not check the
derivations or code in detail.

\end{document}